\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\PP}{\mathcal P}
\newcommand{\hT}{h_T}
\newcommand{\hB}{h_B}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\KB}{K_B}
\newcommand{\KT}{K_T}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\title{Equidistribution of pairs of contacts on lattice paths between two boundaries: a proof of a conjecture of Elizalde and Rubey}
\hypersetup{pdftitle={Equidistribution of pairs of contacts on lattice paths between two boundaries: a proof of a conjecture of Elizalde and Rubey},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 25 December 2026}
\maketitle
\begin{abstract}
Let $T$ and $B$ be two lattice paths with north and east steps that touch only at the origin and at their common endpoint, and consider the lattice paths between $B$ and $T$. A bottom (top) contact of such a path is an east step that it shares with $B$ (with $T$), and a left contact is a north step that it shares with $T$. Elizalde and Rubey conjectured that the pairs (bottom, left) and (bottom, top) have the same joint distribution if and only if $T=(NE)^n$ or $B=(EN)^n$ for some $n$. We prove this conjecture. The proof uses the rank function of the associated lattice path matroid, an elementary lemma on sums of sets of integers, and the generating function of the pair (bottom, top) on the curve $x+y=xy$. The result is formalized in Lean~4.
\end{abstract}

\section{Introduction}
We consider lattice paths that start at the origin and have steps $N=(0,1)$ and $E=(1,0)$. Let $T$ and $B$ be two such paths with the same endpoint $(s,n)$, where $T$ is weakly above $B$, and let $\PP(T,B)$ be the set of the paths from the origin to $(s,n)$ that are weakly below $T$ and weakly above $B$. For $P\in\PP(T,B)$ let $b(P)$ and $t(P)$ be the numbers of $E$ steps that $P$ shares with $B$ and with $T$ (bottom and top contacts), and let $\ell(P)$ and $r(P)$ be the numbers of $N$ steps that $P$ shares with $T$ and with $B$ (left and right contacts). We write $(f,g)\sim(f',g')$ if two pairs of statistics have the same joint distribution over $\PP(T,B)$. Elizalde and Rubey \cite[Theorems~2.1 and~2.2]{er} proved that
\begin{equation}\label{eq:er}
 (b,t)\sim(t,b)\qquad\text{and}\qquad(b,\ell)\sim(t,r)
\end{equation}
for all $T$ and $B$. They asked when more is true, and they stated two conjectures. We prove the first one, \cite[Conjecture~6.6]{er}.

\begin{theorem}\label{thm:main}
Suppose that $T$ and $B$ touch only at the origin and at their common endpoint. Then the following statements are equivalent:
\begin{enumerate}
\item[(i)] $(b,\ell)\sim(b,t)$,
\item[(ii)] $(b,\ell)\sim(\ell,r)$,
\item[(iii)] $(t,r)\sim(b,t)$,
\item[(iv)] $(t,r)\sim(\ell,r)$,
\item[(v)] $T=(NE)^n$ or $B=(EN)^n$ for some $n$.
\end{enumerate}
\end{theorem}

For example, for $T=NNEE$ and $B=ENEN$ there are five paths, and $\sum_Px^{b(P)}y^{\ell(P)}=\sum_Px^{b(P)}y^{t(P)}=x^2+xy+y^2+x+y$.

As explained in \cite{er}, only the implication from (i) to (v) is open. We repeat the argument. By \eqref{eq:er}, (i) is equivalent to (iii), and (ii) is equivalent to (iv). The reflection in the line $y=x$ exchanges $N$ and $E$ and the two boundaries. So it exchanges $b$ with $\ell$ and $t$ with $r$. By the first part of \eqref{eq:er} for the reflected region, $(\ell,r)\sim(r,\ell)$. Statement (i) for the reflected region says that $(\ell,b)\sim(\ell,r)$. So it is equivalent to $(\ell,b)\sim(r,\ell)$, which is (ii). Statement (v) is invariant under the reflection. If $T=(NE)^n$, then the left contacts of a path are exactly the $N$ steps before its top contacts, so $\ell=t$ and (i) holds. If $B=(EN)^n$, then $b=r$ in the same way, and $(b,\ell)\sim(t,r)=(t,b)\sim(b,t)$.

In \cite{er} the conjecture was checked by computer for $n\le6$. The second conjecture, \cite[Conjecture~6.7]{er}, describes the regions in which the number of paths with $i$ bottom contacts and $j$ left contacts depends only on $i+j$. It is proved in \cite{prev}, and it can also be deduced from known theorems on Tutte polynomials. We do not know such a deduction for Theorem~\ref{thm:main}.

\medskip
\noindent\emph{Outline.} In Section~\ref{sec:rank} we show that under the hypothesis (i) there is exactly one set of $2k$ steps of rank $k$ for each $k$, where the rank is that of the lattice path matroid with the bases $\PP(T,B)$. It follows that there is exactly one \emph{neck}, that is, a column in which the two boundaries have distance one. In Section~\ref{sec:add} we show that one of the boundaries touches the diagonal again next to the neck, if the neck is not at an end of the region. This is a consequence of a lemma on sums of sets of integers. In Section~\ref{sec:curve} we use that the generating function of $(b,t)$ is $(xy)^n$ on the curve $x+y=xy$. Its lowest coefficients show that the neck is at an end, and that then (v) holds. Section~\ref{sec:lean} describes the formalization.

\section{Tight sets and the neck}\label{sec:rank}
From now on let $T$ and $B$ be as in Theorem~\ref{thm:main}, let $m=s+n$, and suppose that (i) holds. If $m=0$, then (v) holds with $n=0$. If $m=1$, then $T=B$, and $(b,\ell)$ and $(b,t)$ take different values on the only path, so (i) is false. So we may assume that $m\ge2$. Then $T$ and $B$ have no common step.

The path $T$ has $(b,\ell)=(0,n)$, so by (i) some path has $n$ top contacts, and $n\le s$. The path $B$ has $(b,t)=(s,0)$, so by \eqref{eq:er} and (i) some path has $s$ left contacts, and $s\le n$. Hence $s=n$ and $m=2n$, where $n\ge1$.

We identify a path with the set of the positions of its $N$ steps, which is a subset of $\{1,\dots,2n\}$. The set $\PP(T,B)$ is the set of the bases of a matroid, a lattice path matroid \cite{bmn}, with the rank function
\[
 r(A)=\max_{P\in\PP(T,B)}|P\cap A|\qquad(A\subseteq\{1,\dots,2n\}).
\]
By \cite[Theorem~5.4]{bmn} the statistics $\ell$ and $b$ are the internal and the external activity, so the expansion of the Tutte polynomial over all sets gives
\begin{equation}\label{eq:rank}
 \sum_{P\in\PP(T,B)}(1+Y)^{b(P)}(1+X)^{\ell(P)}=\sum_{A\subseteq\{1,\dots,2n\}}X^{n-r(A)}\,Y^{|A|-r(A)}.
\end{equation}
We call a set $A\subseteq\{1,\dots,2n\}$ \emph{tight} if $|A|=2r(A)$.

\begin{lemma}\label{lem:one}
We have $|A|\le2r(A)$ for all $A\subseteq\{1,\dots,2n\}$, and for $0\le k\le n$ there is exactly one tight set of rank $k$.
\end{lemma}
\begin{proof}
Let $N(a,c)$ be the number of sets $A$ with $n-r(A)=a$ and $|A|-r(A)=c$. By \eqref{eq:rank} and (i),
\begin{equation}\label{eq:N}
 N(a,c)=\sum_{P\in\PP(T,B)}\binom{t(P)}{a}\binom{b(P)}{c}.
\end{equation}
Since $T$ and $B$ have no common step, $b(P)+t(P)\le n$ for all $P$. So $N(a,c)=0$ for $a+c>n$. Since $a+c=n+|A|-2r(A)$, this is the first statement. For $a+c=n$ only the paths with $(t(P),b(P))=(a,c)$ contribute to \eqref{eq:N}, and they contribute $1$. We claim that there is exactly one such path. All its $E$ steps are contacts. An $E$ step on $T$ cannot be followed by a next $E$ step on $B$: if the first of these steps ends at $(j,h)$, then $B$ is weakly below this point at the end of its own $E$ step to the line $x=j$, and it leaves this line at a height of at least $h$. So $B$ contains the point $(j,h)$ of $T$, but $B$ and $T$ do not touch between their ends. So the first $c$ of the $E$ steps are on $B$ and the last $a$ are on $T$. There is exactly one path in $\PP(T,B)$ with this property: it follows $B$ up to the end of the $c$th $E$ step, goes north on the line $x=c$ until it reaches $T$, and then follows $T$. This proves the claim. Hence $N(n-k,k)=1$, and the sets counted by $N(n-k,k)$ are the tight sets of rank $k$.
\end{proof}

Let $\hT(i)$ and $\hB(i)$ be the heights of $T$ and $B$ after $i$ steps. We have $r(\{1,\dots,i\})=\hT(i)$ and $r(\{i+1,\dots,2n\})=n-\hB(i)$, because $T$ has the maximal number of $N$ steps among the first $i$ steps and $B$ has the maximal number of $N$ steps among the last $2n-i$ steps. So Lemma~\ref{lem:one} gives
\begin{equation}\label{eq:half}
 \hB(i)\le i/2\le\hT(i)\qquad(0\le i\le2n).
\end{equation}
In other words, $B$ is weakly below the diagonal $y=x$, and $T$ is weakly above it. Let
\[
 \KB=\{i:\hB(i)=i/2\},\qquad\KT=\{i:\hT(i)=i/2\}
\]
be the sets of the times when $B$ and $T$ are on the diagonal. They consist of even numbers, they contain $0$ and $2n$, and they have no other common element.

A \emph{run} of a set $A$ of integers is a maximal nonempty interval $\{p+1,\dots,q\}\subseteq A$. We say that it starts at $p$ and ends at $q$.

\begin{lemma}\label{lem:runs}
A set $A\subseteq\{1,\dots,2n\}$ is tight if and only if all its runs start at an element of $\KB$ and end at an element of $\KT$.
\end{lemma}
\begin{proof}
Suppose that the runs have this property. A path $P\in\PP(T,B)$ has at most $\hT(q)-\hB(p)=(q-p)/2$ of its $N$ steps in the run $\{p+1,\dots,q\}$. So $r(A)\le|A|/2$, and $A$ is tight by Lemma~\ref{lem:one}.

Now let $A$ be any subset of $\{1,\dots,2n\}$. Let $P$ be the path that takes an $N$ step at the positions in $A$ and an $E$ step at the other positions, except when this step would cross $T$ or $B$; then it takes the other step. Let $h_i$ be the height of $P$ after $i$ steps, let $A_i=A\cap\{1,\dots,i\}$, and let $c_i=|P\cap A_i|$. We show by induction on $i$ that $|A_i|\le2c_i$, and that all runs of $A_i$ have the property in the lemma if $|A_i|=2c_i$. For $i=0$ this is clear. Let $i\ge1$. If $i\notin A$, then $A_i=A_{i-1}$ and $c_i=c_{i-1}$. If $i\in A$ and the step $i$ of $P$ is an $N$ step, then $|A_i|=|A_{i-1}|+1\le2c_{i-1}+1<2c_i$. Now let $i\in A$, and let the step $i$ of $P$ be an $E$ step. Then an $N$ step would cross $T$, so $h_i=\hT(i)$. Let $a<i$ be the last position not in $A$ where $P$ has an $N$ step, or $a=0$ if there is none. In both cases $h_a=\hB(a)$ and $a\notin A$. Between $a$ and $i$ all $N$ steps of $P$ are at positions in $A$, so $c_i-c_a=\hT(i)-\hB(a)$. By \eqref{eq:half} and the induction hypothesis,
\[
 2c_i=2c_a+2\hT(i)-2\hB(a)\ge|A_a|+i-a\ge|A_i|.
\]
If equality holds, then $a\in\KB$, $i\in\KT$, the set $A_i$ is the union of $A_a$ and $\{a+1,\dots,i\}$, and the runs of $A_a$ have the property. Since $a\notin A$, the set $\{a+1,\dots,i\}$ is a run of $A_i$, and the other runs of $A_i$ are the runs of $A_a$. This completes the induction.

If $A$ is tight, then $|A|\le2c_{2n}\le2r(A)=|A|$, so the case $i=2n$ gives the claim.
\end{proof}

By Lemma~\ref{lem:runs} the runs of the tight sets have even length. So the tight set of rank $1$ is one run $D=\{2c-1,2c\}$ with $2c-2\in\KB$ and $2c\in\KT$, and by Lemma~\ref{lem:one} there is exactly one such $c$ with $1\le c\le n$. We describe this in terms of the heights of the $E$ steps. The $j$th $E$ step of a path goes from $x=j-1$ to $x=j$; we say that it is in the column $j$. Let $\beta_j$ and $\tau_j$ be the heights of the $E$ steps of $B$ and $T$ in the column $j$. A path in $\PP(T,B)$ is given by the heights $h_1\le\dots\le h_n$ of its $E$ steps, where $\beta_j\le h_j\le\tau_j$. By \eqref{eq:half} we have $\beta_j\le j-1$ and $\tau_j\ge j$. We have $2c-2\in\KB$ if and only if $\beta_c=c-1$, since both mean that $B$ contains the point $(c-1,c-1)$. In the same way, $2c\in\KT$ if and only if $\tau_c=c$. So there is exactly one column $c$ with $\tau_c-\beta_c=1$. We call it the \emph{neck}. In all other columns,
\begin{equation}\label{eq:wide}
 \tau_j-\beta_j\ge2\qquad(j\ne c).
\end{equation}

\section{Behind and before the neck}\label{sec:add}
\begin{lemma}\label{lem:add}
Let $\cA_0\subseteq \cA$ and $\cB_0\subseteq \cB$ be finite sets of nonnegative integers with $0\in \cA_0$ and $0\in \cB_0$. Let $L=\max \cA$ and $R=\max \cB$, and suppose that $L\notin \cA_0$ and $R\notin \cB_0$. Suppose that every integer $y$ with $0\le y\le1+L+R$ has exactly one representation of one of the forms
\[
 y=a+b\quad(a\in \cA_0,\ b\in \cB_0),\qquad y=1+a+b\quad(a\in \cA,\ b\in \cB).
\]
Then $1\in \cA$ or $1\in \cB$.
\end{lemma}
\begin{proof}
We use the following consequence of the uniqueness: if $a+b=a'+b'$ with $a,a'\in \cA$ and $b,b'\in \cB$, then $a=a'$ and $b=b'$. We call this property (U).

The elements of $\cA_0+\cB_0$ are at most $L+R-2$. So $L+R=1+a+b$ with $a\in \cA$ and $b\in \cB$, and $a=L-1$ or $b=R-1$. By symmetry we may assume that $L-1\in \cA$. Let $d\ge1$ be minimal with $R-d\in \cB$. This number exists because $0\in \cB$ and $R\ge1$. We have $d\ge2$, because $d=1$ would give $(L-1)+R=L+(R-1)$, which contradicts (U).

We claim that for every $u\in \cA$ with $u+1\notin \cA$ the integers $u,u-1,\dots,u-d+1$ are in $\cA$; in particular they are nonnegative. The claim implies the lemma: let $u$ be maximal with $\{0,\dots,u\}\subseteq \cA$. Then $u\ge d-1\ge1$, and $1\in \cA$.

We prove the claim by downward induction on $u$. Let $u\in \cA$ and $u+1\notin \cA$, and suppose that the claim holds for all larger numbers. Suppose that $u-j\in \cA$, where $0\le j$ and $j+1<d$. We have to show that $u-j-1\in \cA$. Let $y=u+R-j$. Then $0\le y\le L+R$. If $y=a_0+b_0$ with $a_0\in \cA_0$ and $b_0\in \cB_0$, then (U) gives $b_0=R$, but $R\notin \cB_0$. So $y=1+a+b$ with $a\in \cA$ and $b\in \cB$, that is,
\begin{equation}\label{eq:y}
 a+b=(u-j-1)+R.
\end{equation}
If $b=R$, then $u-j-1=a\in \cA$, as required. Suppose that $b\ne R$. Then $b\le R-d$, so $a\ge u-j-1+d>u$. Let $\{a,\dots,v\}$ be the maximal interval in $\cA$ that starts with $a$. Then $v>u$ and $v+1\notin \cA$, so $v-d+1,\dots,v$ are in $\cA$ by the induction hypothesis. We have $a>v-d$, because otherwise $v-d\in \cA$ and $(v-d)+R=v+(R-d)$ contradicts (U). If $a+j+1\le v$, then $a+j+1\in \cA$, and \eqref{eq:y} gives $(a+j+1)+b=u+R$, which contradicts (U), as $b\ne R$. So $a+j+1>v$. Let $a'=a+j+1-d$. Then $v-d<a'<a$, so $a'\in \cA$. By \eqref{eq:y} we have $a'+b=u+(R-d)$, and (U) gives $a'=u$. But then $v-d<u<u+1\le v$, so $u+1\in \cA$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:touch}
If $1<c<n$, then $2c-4\in\KB$ or $2c+2\in\KT$.
\end{lemma}
\begin{proof}
Let $D=\{2c-1,2c\}$. We call a subset of $\{1,\dots,2c-2\}$ a left set and a subset of $\{2c+1,\dots,2n\}$ a right set. Let $\cA_0$ and $\cA$ be the sets of the numbers $|S|/2$ for the left sets $S$ such that $S$ is tight and such that $S\cup D$ is tight, respectively. Let $\cB_0$ and $\cB$ be the corresponding sets for the right sets. We use Lemma~\ref{lem:runs}, and we recall that $2c-2\in\KB$ and $2c\in\KT$.

If a left set $S$ is tight, then $S\cup D$ is tight: either $D$ is a run of $S\cup D$, or the last run of $S$ ends at $2c-2$ in $S$ and at $2c$ in $S\cup D$. So $\cA_0\subseteq \cA$, and in the same way $\cB_0\subseteq \cB$. The empty set gives $0\in \cA_0$ and $0\in \cB_0$. The left set $\{1,\dots,2c-2\}$ shows that $\max\cA=c-1$. It is not tight, since $2c-2\in\KB$ is not in $\KT$. So $c-1\notin \cA_0$. In the same way $\max\cB=n-c$, and $n-c\notin \cB_0$.

The runs of a tight set start and end at even numbers, so a tight set $U$ contains $D$ or is disjoint from $D$. If $U\cap D=\emptyset$, then $U=S\cup S'$ with a left set $S$ and a right set $S'$, and $U$ is tight if and only if $S$ and $S'$ are tight. If $D\subseteq U$, then $U=S\cup D\cup S'$, and $U$ is tight if and only if $S\cup D$ and $S'\cup D$ are tight. Here the run of $U$ that contains $D$ starts where the run of $S\cup D$ that contains $D$ starts, and it ends where the run of $S'\cup D$ that contains $D$ ends. In the first case the rank of $U$ is $|S|/2+|S'|/2$, and in the second case it is $1+|S|/2+|S'|/2$. By Lemma~\ref{lem:one} there is exactly one tight set of each rank $0,\dots,n$, and $n=1+(c-1)+(n-c)$. So the hypotheses of Lemma~\ref{lem:add} are satisfied, and $1\in \cA$ or $1\in \cB$.

Let $1\in \cA$. Then there is a left set $S$ with two elements such that $S\cup D$ is tight. The set $S$ is not tight, because $D$ is the only tight set of rank $1$. So $2c-2\in S$, since otherwise the runs of $S$ would be runs of $S\cup D$. The run of $S\cup D$ that contains $D$ starts at an even number less than $2c-2$. Since $S$ has only two elements, this number is $2c-4$, and $2c-4\in\KB$. In the same way, $1\in \cB$ gives $2c+2\in\KT$.
\end{proof}

\section{The generating function on a curve}\label{sec:curve}
Let $F(x,y)=\sum_{P\in\PP(T,B)}x^{b(P)}y^{t(P)}$, and let
\[
 x=u,\qquad y=-\frac u{1-u}=-u-u^2-\cdots
\]
in the ring $\mathbb Z[[u]]$. Then $x+y=xy=-u^2/(1-u)$.

\begin{lemma}\label{lem:curve}
For these power series, $F(x,y)=(xy)^n$.
\end{lemma}
\begin{proof}
By (i) we have $F(x,y)=\sum_Px^{b(P)}y^{\ell(P)}$. We use \eqref{eq:rank} with $Y=x-1$ and $X=y-1$. These power series are invertible, and $XY=xy-x-y+1=1$. So
\[
 F(x,y)=\sum_{A}X^{n-r(A)}Y^{|A|-r(A)}=\sum_AX^{n-|A|}=X^n(1+X^{-1})^{2n}=\Bigl(\frac{y^2}{y-1}\Bigr)^n=(xy)^n,
\]
since $x(y-1)=y$.
\end{proof}

So the order of $F(x,y)$ in $u$ is $2n$. The weight $x^{b(P)}y^{t(P)}$ of a path has the order $b(P)+t(P)$. The rotation by $180^\circ$ replaces $T$ and $B$ by the reversals of $B$ and $T$, and it exchanges $b$ and $t$. By \eqref{eq:er} it does not change $F$. It maps the neck $c$ to the neck $n+1-c$ and the elements $i$ of $\KB$ to the elements $2n-i$ of the new set $\KT$. So Lemma~\ref{lem:curve} and \eqref{eq:half}, \eqref{eq:wide} also hold for the rotated region, and in the following two lemmas we may use the rotation.

\begin{lemma}\label{lem:end}
If $c=1$, then $T=(NE)^n$. If $c=n$, then $B=(EN)^n$.
\end{lemma}
\begin{proof}
By rotation it is sufficient to prove the first statement. We have $\tau_1=1$. Let $r\ge1$ be maximal with $\tau_j=j$ for $1\le j\le r$, and suppose that $r<n$. Then $\tau_{r+1}\ge r+2$.

For a point $(j,h)$ between $B$ and $T$ let $V(j,h)$ be the sum of the weights of the paths from the origin to $(j,h)$ between $B$ and $T$, where every $E$ step on $B$ has the weight $x$, every $E$ step on $T$ has the weight $y$, and all other steps have the weight $1$. We show that
\begin{equation}\label{eq:V}
 V(j,h)=x^jy^h\qquad\text{if }h\le j\text{ and }h\le r,
\end{equation}
by induction on $j+h$. For $j=h=0$ this is clear. Let $h<j$. The $E$ step to $(j,h)$ is not on $T$, as $\tau_j\ge j$. If it is on $B$, then it is the only possible last step, and $V(j,h)=x\cdot x^{j-1}y^h$. If it is not on $B$, then $h\ge1$, and
\[
 V(j,h)=V(j-1,h)+V(j,h-1)=x^{j-1}y^{h-1}(y+x)=x^jy^h.
\]
Let $h=j\ge1$. The $E$ step to $(j,j)$ is on $T$, since $j\le r$, and it is not on $B$. The point $(j-1,j)$ can only be reached from $(j-1,j-1)$, since $T$ contains $(j-1,j-1)$. So
\[
 V(j,j)=y\,V(j-1,j-1)+V(j,j-1)=x^{j-1}y^{j-1}(y+x)=x^jy^j.
\]
This proves \eqref{eq:V}.

A path in $\PP(T,B)$ has an $N$ step from the height $r$ to the height $r+1$. It starts at a point $(j,r)$ with $j\ge r$, since $T$ contains $(r,r)$. By \eqref{eq:V} the paths with this step have the total weight $x^jy^r$ times a power series in $u$. So modulo $u^{2r+1}$ only the paths with $j=r$ contribute, and
\[
 F(x,y)\equiv Mx^ry^r\equiv(-1)^rMu^{2r}\pmod{u^{2r+1}},
\]
where $M$ is the number of paths from $(r,r+1)$ to $(n,n)$ between $B$ and $T$ without top and bottom contacts. The heights $h_j=\tau_j-1$ for $j>r$ give such a path, because $\tau_j-1\ge r+1$ and $\tau_j-1>\beta_j$ by \eqref{eq:wide}. So $M\ge1$, and the order of $F(x,y)$ is $2r<2n$. This contradicts Lemma~\ref{lem:curve}. Hence $r=n$, and $T=(NE)^n$.
\end{proof}

\begin{lemma}\label{lem:inner}
We have $c=1$ or $c=n$.
\end{lemma}
\begin{proof}
Suppose that $1<c<n$. By Lemma~\ref{lem:touch} and by rotation we may assume that $2c+2\in\KT$, that is, $\tau_{c+1}=c+1$. We have $\beta_c=c-1$ and $\tau_c=c$. Moreover,
\begin{equation}\label{eq:next}
 \tau_{c-1}=c,\qquad\beta_{c+1}=c-1.
\end{equation}
Indeed, $\tau_{c-1}\in\{c-1,c\}$, and $\tau_{c-1}=c-1$ would mean that the point $(c-1,c-1)$, which is on $B$, is also on $T$. The second equation follows from the first one by rotation.

In the column $c$ every path is on $B$ with $h_c=c-1$ or on $T$ with $h_c=c$. We define four sums of weights, where a weight now is the product of the weights $x$ and $y$ of the contacts in the given columns, and the heights are weakly increasing and between the $\beta_j$ and the $\tau_j$. If there are no columns, which happens in $G'$ for $c=2$ and in $H'$ for $c=n-1$, then the sum is $1$.
\begin{itemize}
\item $G$: columns $1,\dots,c-1$ with $h_{c-1}\le c-1$.
\item $G'$: columns $1,\dots,c-2$ with arbitrary heights.
\item $H$: columns $c+1,\dots,n$ with $h_{c+1}\ge c$.
\item $H'$: columns $c+2,\dots,n$ with arbitrary heights.
\end{itemize}
If $h_c=c-1$, then $h_{c-1}\le c-1$, and either $h_{c+1}\ge c$, or $h_{c+1}=c-1$ is a bottom contact by \eqref{eq:next}. If $h_c=c$, then $h_{c+1}\ge c$, and either $h_{c-1}\le c-1$, or $h_{c-1}=c$ is a top contact by \eqref{eq:next}. The heights in the columns $1,\dots,c-2$ are at most $\tau_{c-1}=c$, and those in the columns $c+2,\dots,n$ are at least $\beta_{c+1}=c-1$, so in the two cases with a second contact there is no further condition. Hence
\[
 F(x,y)=xG(H+xH')+y(G+yG')H=(x+y)GH+x^2GH'+y^2G'H.
\]
Let $G_0,G_0',H_0,H_0'$ be the constant terms of $G,G',H,H'$. They are the numbers of choices of the heights without contacts. Since $x+y\equiv-u^2$ and $x^2\equiv y^2\equiv u^2$ modulo $u^3$, and since the order of $F(x,y)$ is $2n\ge6$ by Lemma~\ref{lem:curve}, we get
\begin{equation}\label{eq:zero}
 -G_0H_0+G_0H_0'+G_0'H_0=0.
\end{equation}
We compare $H_0$ and $H_0'$. In the choices counted by $H_0$ we have $c\le h_{c+1}<\tau_{c+1}=c+1$, so $h_{c+1}=c$, and this is not a contact by \eqref{eq:next}. The other heights are at least $c$. In the choices counted by $H_0'$ all heights are also at least $c$, because the height $c-1$ in a column $j\ge c+2$ would be equal to $\beta_j$. So $H_0=H_0'$, and \eqref{eq:zero} gives $G_0'H_0=0$. But by \eqref{eq:wide} the heights $h_j=\tau_j-1$ for $j\le c-2$ and $h_j=\beta_j+1$ for $j\ge c+1$ have no contacts, and $\beta_{c+1}+1=c$. So $G_0'\ge1$ and $H_0\ge1$, a contradiction.
\end{proof}

Lemmas~\ref{lem:inner} and~\ref{lem:end} show that (i) implies (v). This completes the proof of Theorem~\ref{thm:main}.

\section{The formal proof}\label{sec:lean}
The Lean files are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit \texttt{c68934454c265c557fd9560b0a9fa2a990118fd6}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. A path is given by the set of the positions of its $N$ steps, where the positions start with $0$. Theorem~\ref{thm:main} is the following theorem, with some symbols written in ASCII.
{\small
\begin{verbatim}
structure Region (m : Nat) (T B : Finset Nat) : Prop where
  subT : T <= range m
  subB : B <= range m
  card : T.card = B.card
  lt : forall i, 0 < i -> i < m -> ht B i < ht T i

def SameDist (m : Nat) (T B : Finset Nat)
    (f g f' g' : Finset Nat -> Nat) : Prop :=
  forall i j, cnt m T B f g i j = cnt m T B f' g' i j

theorem conjecture_6_6 {m : Nat} (hR : Region m T B) : List.TFAE [
  SameDist m T B (fun P => ec m P B) (fun P => nc m P T)
                 (fun P => ec m P B) (fun P => ec m P T),
  SameDist m T B (fun P => ec m P B) (fun P => nc m P T)
                 (fun P => nc m P T) (fun P => nc m P B),
  SameDist m T B (fun P => ec m P T) (fun P => nc m P B)
                 (fun P => ec m P B) (fun P => ec m P T),
  SameDist m T B (fun P => ec m P T) (fun P => nc m P B)
                 (fun P => nc m P T) (fun P => nc m P B),
  exists n, m = 2 * n /\ (T = evens n \/ B = odds n)]
\end{verbatim}
}
Here \texttt{ht S i} is the height after $i$ steps, and \texttt{cnt m T B f g i j} is the number of paths $P\in\PP(T,B)$ with $f(P)=i$ and $g(P)=j$. The functions \texttt{ec} and \texttt{nc} are the numbers of common $E$ steps and common $N$ steps of two paths. The sets \texttt{evens n} and \texttt{odds n} are the paths $(NE)^n$ and $(EN)^n$. \texttt{List.TFAE} says that the statements in the list are equivalent.

The formal proof follows the proof above. It does not use matroids; equation~\eqref{eq:rank} is the theorem \path{contact_formula}, and \eqref{eq:er} is contained in \path{cnt_top_bot} and \path{cnt_top_right}, for boundaries that touch only at their ends. These theorems were already proved for \cite{prev}. Lemma~\ref{lem:one} is \path{Equi.oneTight}, and Lemma~\ref{lem:runs} is contained in \path{Cl.tight} and \path{Tight.cl}. Lemma~\ref{lem:add} is \path{additive}, and Lemma~\ref{lem:touch} is \path{touchLemma}. Lemma~\ref{lem:curve} is \path{Equi.onCurve}, Lemma~\ref{lem:end} is based on \path{end_case}, and Lemma~\ref{lem:inner} is contained in \path{no_left} and \path{no_right}. The file \path{Proofs/Check/ContactAll.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We searched for earlier proofs on 25 December 2026 (arXiv, Zenodo, GitHub, and the web) and did not find any. We also searched the available texts of papers that cite \cite{er}, and none of them treats \cite[Conjecture~6.6]{er}. For a few of these papers we could read only a preprint version.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}